\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=161mm,textheight=254mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}
\theoremstyle{definition}

\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcommand{\len}{\ell}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\PP}{\mathbb P}

\newcommand{\OO}{\mathcal O}

\newcommand{\cV}{\mathcal V}

\newcommand{\chh}{\operatorname{ch}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\one}{\mathbf1}
\newcommand{\ii}{\mathcal I}
\newcommand{\cD}{\mathcal D}

\hypersetup{pdftitle={Graphical descent in degree two for trivariate diagonal harmonics},pdfauthor={Eren Ercan}}
\title[Graphical descent in degree two]{Graphical descent in degree two for trivariate diagonal harmonics}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{30 December 2026}
\begin{document}
\begin{abstract}
We prove the graphical coefficient comparison separately at every monomial of degree two in the third alphabet. Taking the leading coefficient commutes with imposing the plane moment equations. In each piece the operators on the scalar seed attain the spanning tree count and the ungraded character is the signed permutation character on the critical group. We give the bigraded character and identify the coefficient ideal by a single colon in the plane, followed by rotation. In plane degree $e$, any $e+1$ distinct directions suffice. We compute the kernel for fewer directions and show that multiplication by a series in the displacement has Jordan type determined by its order. The key algebra assigns two points to nested sets of sites, with arbitrarily many free points. Its dimension counts the trees omitting the edge between the two points. We also give an operator lower bound in unbounded third degree by exchanging the two ends of the graph. All dimension comparisons hold for weights of total zero with nonzero proper subsums.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{The comparison at each pair}
Haiman conjectured that the dimension of the trivariate diagonal harmonics on $n$ labels is $2^n(n+1)^{n-2}$ \cite{H}. A refinement due to Bergeron and Pr\'eville-Ratelle uses labelled Tamari intervals \cite{BP}. Graphical descent breaks the dimension problem into a comparison at each leading monomial \cite{T,Al}. We prove this comparison throughout degree two in one alphabet. For example, if two upper labels miss the same $r$ vertices, one of them the root, and have $m$ common neighbours outside the pair, the operator space at this monomial has dimension
\[
                 m(m+2)(m+r)^{r-1}(m+r+2)^{m-1}.
\]
The cases with different sets of missing neighbours enter the proof even for this formula.

Give $n$ labels nonzero complex weights with no vanishing nonempty subsum. Adjoin a root of weight the negative of their sum. Equivalently the $N=n+1$ weights sum to zero and all nonempty proper subsums are nonzero. The ordinary case has weights one off the root. Use coordinates $X_i=(x_i,y_i)$ and a third coordinate $z_i$, all zero at the root. Impose the moments
\[
                         \sum_i w_i f(X_i,z_i)=0
\]
for all polynomials $f$, including the root in the sum. We may change the origin for the plane equations by subtracting any one point from all the others. Denote the plane polynomial ring by $P$, the plane moment algebra by $D$ and the three-row algebra by $R$.

At fixed $z$ degree compare monomials by the bits recording zero exponents in decreasing label order, then the bits recording exponents one, and so on, using $0<1$. The cyclic plane module on a monomial modulo earlier terms in $R$ is $Q$. Forming the same piece first with only moments divisible by $z$ in their single-column argument and then imposing the plane moments gives $Q^+$. On the harmonic side let $\cV$ be the coefficients of this monomial in elements of the same $z$ degree with all earlier coefficients zero, taken in the space generated from the top scalar harmonic by partial derivatives and the operators
\[
      \sum_i X_{a,i}\partial_{(x_i,y_i,z_i)}^\beta,\qquad
         |\beta|\ge1,\qquad (X_{1,i},X_{2,i},X_{3,i})=(x_i,y_i,z_i).
\]
Here the operators sum over nonroot labels. At ordinary weights the seed is the Vandermonde. Differential pairing gives $Q^+\twoheadrightarrow Q\twoheadrightarrow\cV^\vee$, with the common $z$ shift suppressed.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
Hypotheses & Conclusion & Location\\\midrule
Any marked pair & The three quotients agree and their dimension counts spanning trees & \hyperref[main]{Theorem A}\\
Nested sets & The assignment quotient counts spanning trees omitting $dc$ & \hyperref[assign]{Theorem B}\\
Block symmetries & The two plane gradings yield the character and the signed critical group action & \hyperref[formula]{Sections 3 and 4}\\
Reversed rooting & The operators give at least $\kappa(G)$ independent coefficients & \hyperref[reverse]{Theorem C}\\
\bottomrule
\end{tabularx}
\end{center}

Every square reduces to earlier pairs by the linear moment. At $z_dz_c$, $d<c$, the earlier degree-two monomials meet a label larger than $c$ or have the form $z_i z_c$, $d<i<c$. Put
\[
 B=[1,d-1],\quad M=[d+1,c-1],\quad E=\{0,c+1,\ldots,n\},\quad
 A=B\cup M,\quad K=A\cup E .
\]
Write $m=|B|$, $l=|M|$, $r=|E|$, $a=m+l$, $k=a+r=N-2$. The graph $G$ has a clique on $K$, the edge $dc$, edges from $d$ to $B$ and from $c$ to $A$. Set
\[
       u=x_c-x_d,\qquad v=y_c-y_d,\qquad y_M=\prod_{i\in M}(y_i-y_d).
\]
Products over other subsets of $K$ use the same convention.

\begin{maintheorem}\label{main}
For every pair and all the indicated weights,
\begin{equation}\label{answer}
 Q^+\simeq Q\simeq\cV^\vee,\qquad
 \boxed{\displaystyle\dim Q=\kappa(G)=
 \frac{N^m(N-1)^l k^r}{k}
         \left(\frac{m(a+2)}N+\frac l{N-1}\right),}
\end{equation}
where $\kappa(G)$ counts spanning trees. For permutations of the three blocks preserving the weights and fixing the root, the ungraded trace is the sign times
\begin{equation}\label{trace}
 \kappa(G)N^{b-m}(N-1)^{j-l} k^{e-r},
\end{equation}
where $b,j,e$ count cycles on $B,M,E$, respectively. This is the signed critical group character. The bigraded formula is \eqref{W}. Equivalently the common cyclic algebra is the joint image in the rotations of the single quotient
\begin{equation}\label{colon}
                  D\big/\big((v y_M)D :_D y_M y_E\big).
\end{equation}
If $l=0$, the transposition of equally weighted marks acts as well.
\end{maintheorem}

For $a=0$ the graph is disconnected, and the quotient vanishes by the prefix trace formula of \cite[Section 2]{Al}. We take $a>0$ below. Formula \eqref{answer} answers the question at the end of \cite{AC}. The total character in $z$ degree two and generation on the entire degree were known from \cite{TV,TP}. The passage from this total to one monomial requires a bound at every pair. The syzygies of permutation graphs in \cite{Perm} concern the reduced union of full permutations. Here the two assignments can repeat a site and their lists of sites can differ. The moment condition also matters. A vanishing subsum can already make the full coinvariant algebra infinite dimensional \cite{Res}.

The comparison is in the ordinary first power. The higher-power
counterexamples of \cite{Higher} let the power of the alternating
ideal grow. Neither comparison determines the full first-power
character in arbitrary third degree.

We use the plane spline quotient $T$. Its relations are the traces $\sum_i w_i f_i$ of tuples in $P$ with $f_i-f_j\in(X_i-X_j)$ on each edge. Parentheses on a plane difference denote the ideal of both coordinates. We have $D\twoheadrightarrow T\twoheadrightarrow Q^+$ by \cite[Lemma 2.2]{Al}. The same graph and the same weights will be used with several choices of origin. The comparison with $T$ will be made after taking the quotient by $v$. The full spline quotient can have larger length \cite[Theorem G]{Al}.

\section{Two assignments to nested sets}
Let $\ii$ be the ideal in $P$ of the reduced union of all assignments $d\to B$, $c\to A$, with repetitions allowed. The ideal is taken before the moment equations. The $r$ labels in $E$ are free before fixing translation. Put
\[
    I_d=\prod_{i\in B}(X_i-X_d),\qquad I_c=\prod_{i\in A}(X_i-X_c),
     \qquad L=D/\ii D,\qquad H=\chh(L/vL).
\]
The character $\chh$ uses $q,t$ for the two plane degrees. A quotient by the empty product is zero.

\begin{maintheorem}\label{assign}
On $L$, all nonzero linear combinations of $u,v$ have the same kernel, and
\begin{align}
  \ii D &=\bigcap_{(\alpha,\beta)\ne(0,0)}
          \left(I_dD+I_cD+(\alpha u+\beta v)D\right),\label{sat}\\
 \chh L&=\frac{qH(q,t)-tH(t,q)}{q-t},\qquad
 \boxed{\dim L=ma N^{m-1}(N-1)^l k^{r-1}.}\label{assdim}
\end{align}
The dimension is the number of spanning trees of $G$ omitting $dc$.
\end{maintheorem}

We first prove \eqref{sat} and the character assertion. Sections~\ref{formula} and~\ref{count} will evaluate the length. When $m=0$ the assertions on $L$ are immediate. For $m>0$ put $X_d=0$ and impose $v=0$, writing $s=u$. On this line the image of $\ii$ equals the sum of the images of $I_d,I_c$ already before imposing any moments. Indeed expand a polynomial in the $y_i$, $i\in K$. In the coefficient of $y^h$ only sites of height zero can be used in an assignment. With $Z=\{i\in K:h_i=0\}$ set
\[
   P_S(T)=\prod_{i\in S\cap Z}(T-x_i),\qquad
   f=P_B(0),\quad g=P_A(s),\quad z=|B\cap Z|,\quad b=|A\cap Z|,\quad L_0=|Z|.
\]
The coefficient must vanish at $x_i=0,x_j=s$ for every $i\in B\cap Z$, $j\in A\cap Z$. These conditions give $(f,g)$. The two products form a reduced complete intersection, since the linear components just described have codimension two and are distinct and generically reduced, also when $i=j$. An empty list of assignments gives the unit ideal. Restoring $y^h$ puts each multiple of $f,g$ in the respective product ideal. Rotation proves one inclusion of \eqref{sat}.

\subsection{Strictness on the line}
We recall the scalar calculation of \cite[Section 3]{T} and \cite[Section 4]{AC}. In $D/(v)$ use the $y$ filtration in numerical order $E<M<B<c$, with $d$ the new root. The last label $c$ has height zero. Use the order of bits from Section~1. For a height vector on $K$ a vertex $i$ has as possible parents the larger labels at its height and the smaller ones one level down. Vertices of height zero can also point to the root. The scalar piece is a complete intersection in the $x$ variables with degrees the parent counts, with a zero count giving a zero piece. This rule follows by taking traces in the scalar spline basis and summing the lengths over trees. The truncation to height zero at $c$ discards an initial segment. At a nonzero piece the zero clique has vertices $Z,d,c$ and the remaining vertices have no edge to $d,c$. We can use the two equations
\begin{equation}\label{twotraces}
           w_d P_K(0)+w_c P_K(s),\qquad s P_K(s)
\end{equation}
along with a list $J$ of other scalar equations. In fact use $P_K(T),TP_K(T)$ for the last two monic Newton polynomials on this clique. The change is triangular. Write $F=P_K(0)/f$, $G'=P_K(s)/g$ as polynomial products.

\begin{lemma}\label{intersection}
In the induced filtration in $D/(v)$, the two images have associated graded ideals $(f),(g)$. Their sum has associated graded ideal $(f,g)$, and their intersection is spanned by images of the intersection before moments on the line and by restrictions of global common elements.
\end{lemma}
\begin{proof}
For either individual ideal this is the one-assignment calculation of \cite[Lemma 4.1]{AC}. Its order condition holds for both, since $B,A$ are final segments. Interchanging $c,d$ for the second ideal leaves the $y$ variables unchanged on the line. To recall the length argument, adjoining $f$ changes the last two degrees from $L_0,L_0+1$ to $z,L_0$, since the equations become $f,P_K(s)$. The rank lower bound comes from allowing $s$ to vary before imposing the total linear $x$ moment. At $s=1$ one has two separate plane algebras at the endpoints, with the assignment imposed at the first endpoint. By the complementary annihilator theorem this counts the trees containing $dc$ with a neighbour of $d$ in $B$ and none in $K\setminus B$. The scalar upper count gives the same fraction $z/(L_0+1)$ after summing. The proof in \cite{AC} uses arbitrary admissible weights.

In the scalar piece one has
\[
                        (f)\cap(g)=(fg,fF).
\]
Indeed $J,f,g$ is a system of parameters since its ideal contains \eqref{twotraces} together with $J$. If neither product is a unit, use regularity of $f,g$ modulo $J$ to compare $fD_1=gD_2$ modulo the two traces. Subtracting their multiples leaves an equality $f(D_1-FD_3)=g(D_2-G'D_4)$ modulo $J$. This proves one inclusion and \eqref{twotraces} the other. If $f=1$ then $fF$ belongs to $(g)$ by the first trace. The case $g=1$ is immediate.

Both generators lift to the intersection at the given filtration step. The term $y^h fg$ belongs to both polynomial ideals on the line, because each positive-height site contributes its $y$ factor in either membership test. For $y^h fF$ use
\[
 w_d\prod_{i\in K}\ell_i(X_i-X_d)+w_c\prod_{i\in K}\ell_i(X_i-X_c)=0
                       \qquad\text{in }D,
\]
the moment of $\prod_i\ell_i(X_i-T)$. Choose $x$ on zero heights and $y$ on positive heights and restore the other powers. Either product is in both ideals after moments. These lifts allow arbitrary scalar multipliers. Descending the finite filtration proves the assertion on the intersection. It also gives strictness for the sum, since any cancellation between two representatives can be removed by subtracting the same intersection lift with opposite signs.
\end{proof}

\subsection{Lifting as the line varies}
Here are the details of the projective-line argument, since a sum of ideals after specializing the line need not lift term by term. Work in each total degree on $\PP^1$. Let $\mathcal P,\cD$ be the bundles obtained from $P,D$ by imposing $\alpha u+\beta v=0$. Write $\mathcal U_i,\mathcal V_i$ for the images of $I_i$ in these bundles, $i=d,c$. Images and their sums and intersections have constant rank by change of plane coordinates. Let $U,V$ denote the respective intersections. Lemma~\ref{intersection} gives a surjection $U\oplus(C\otimes\OO)\to V$ where $C$ is a space of constant global common elements in $D$. Thus $H^1(U)\to H^1(V)$ is onto.

For $i=d,c$ the map on sections of $\mathcal U_i\to\mathcal V_i$ is onto. To see this, lift a section first to $D$. The bundle $\cD$ has a presentation with relations of twist $-1$, so this lift exists by vanishing of $H^1(\OO(-1))$ and of second cohomology on the line. The algebra $D/I_iD$ embeds in $D$ by multiplication by the product of complementary coordinates based at $i$ \cite[Theorem 1]{T}. On $D$ multiplication by $\alpha u+\beta v$ has constant kernel by the same theorem, hence also on that submodule. In any such module the intersection of the images is zero. The images form a subbundle isomorphic to a sum of copies of $\OO(-1)$, by dividing the domain of multiplication by that kernel. The lift therefore belongs to $I_iD$.

Now compare the short exact sequences for the two sums with kernels $U,V$. The connecting class of a section of $\mathcal V_d+\mathcal V_c$ lifts to $H^1(U)$, and then comes from a section of $\mathcal U_d+\mathcal U_c$ since the $\mathcal U_i$ are globally generated. Subtract its image and use the individual lifts. This proves surjectivity for the sums on sections.

If an element belongs to the right side of \eqref{sat}, lift its section by this surjectivity and then by $P\to H^0(\mathcal P)$, using the same twist argument. The resulting polynomial vanishes on every assignment, since we can choose a line containing the displacement of the two assigned points. Its image agrees with the given element on every line, hence in $D$ by the constant kernel there. This proves \eqref{sat}.

Detection on all lines implies the common kernel property on $L$. If one linear coordinate kills a class, then on every line except its own zero line every other coordinate kills it too. This persists at the missing line by constant rank. With $J'$ the quotient by the common kernel, we have $H(q,t)=\chh L-t\chh J'$ and $H(t,q)=\chh L-q\chh J'$. This proves the character in \eqref{assdim}.

\section{The quotient in one direction}\label{formula}

Use consecutive colours refining the blocks $E,M,B$ with constant weights on each. The label used as original root can be a singleton. We compute fixed spaces of the product of symmetric groups on the colours. Put $[j]=1+q+\cdots+q^{j-1}$ and $[0]=0$, and use the corresponding factorials. In the one-root order $E<M<B$ on $K$, let $p_i$ count possible parents at height $h_i$ as in Section~2, now just with root $d$. Use heights weakly decreasing within each colour, and let $C'$ range over cells of common height and colour. Define
\[
 R_h(q,t)=t^{\sum_i h_i}\,
          \frac{\prod_{i\in K}[p_i]}{[L_0]\prod_{C'}[|C'|]!}.
\]
Here $L_0=|Z|$ denotes the number at height zero, regardless of the original name of the root. Only positive parent counts occur in the sums. For clarity, in the next formulas take $H$ also on the fixed space. Write $C=\chh(T/vT)$, and let $D_A$ be the character of the single assignment of the merged mark to $A$, after giving that mark weight $w_d+w_c$ and imposing the moments. Then
\begin{equation}\label{series}
 D_A=\sum_h R_h[b],\qquad H=\sum_h R_h[b][z],\qquad
 C=\sum_h R_h[b][z+1]=D_A+qH .
\end{equation}
Let $W$ be the joint image of $T$ in all rotations of $T/vT$. On $W$ the pencil has common kernel as in Section~2. Hence
\begin{equation}\label{W}
         \boxed{\chh W=\frac{qC(q,t)-tC(t,q)}{q-t}
                         =C(q,t)+t\chh L .}
\end{equation}
Indeed $D_A$ is symmetric in the two plane degrees. We will identify $W$ with the algebra in Theorem~\ref{main}.

\begin{proof}[Proof of \eqref{series}]
The first formula is the one-root scalar calculation, replacing the degree $L_0$ equation by evaluation on $A\cap Z$ \cite[Section 3]{T}. For the second, adding $c$ changes the scalar factor $[L_0]$ to $[L_0][L_0+1]$ and Lemma~\ref{intersection} replaces these by $[z][b]$. For the fixed spaces, one can use the averaged scalar basis in \cite[Sections 2 and 3]{T}. At an orbit maximum the two replaced equations are invariant. The other equations can be chosen invariant by using the monic basis in each cell, with the two top equations replaced by \eqref{twotraces}. The Koszul calculation thus divides the scalar product by the cell factorials. The extra equations lift at the maximum by multiplying by $y^h$ before averaging. This gives spanning, since the remaining scalar equations already hold at the maximum in the averaged ambient filtration. For independence the largest labelled term in an average is a nonzero multiple of the chosen cell invariant there. Its independence follows from the labelled equality. The same argument applies to the first formula.

For the last formula note first that $T/(u,v)$ is the one-assignment algebra for $D_A$. On merging the marks a spline restricts to a spline on the clique with the merged vertex adjacent to $A$. Conversely all its traces lift, by duplicating the value at the merged vertex. The one-point assertion follows by subtracting an interpolation on the clique. In $T/vT$ the ideal generated by $u$ is a quotient of $L/vL$ with degree shift $q$. Indeed the product differences at $d$ multiplied by $u$ give traces supported at $d$. The same is true at $c$. On the line the two product ideals suffice by Section~2. This gives the upper bound $D_A+qH$.

For the opposite bound we prove the isomorphism
\begin{equation}\label{image}
       T/vT\ \simeq\ y_E\big(D/(\Ann_D(y_M),v)\big)
\end{equation}
with the shift of $y_E$ removed. Its right side as a cyclic quotient is \eqref{colon}. To see the surjection, keep $d$ at the origin. The complementary annihilator theorem gives
\[
              \Ann_D(y_M)=(X_c)\prod_{i\in B\cup E}(X_i).
\]
A spline can be interpolated on $K$ by a single polynomial with coefficients in $P$. Indeed on adjoining a point the discrepancy belongs to the product of the difference ideals to all old points, by independence of these differences. Replace the new point in those factors by the polynomial variable. Subtract this common interpolation. The two remaining values $f_d,f_c$ agree modulo $(u,v)$ and belong respectively to $I_d,I_c$.

To verify the trace calculation directly, use instead the following generating splines. First remove the value at $c$ by a polynomial vanishing on $A$ and evaluated on both marks, with entries zero on $K$. This is possible since $f_c\in I_c$. The remaining value at $d$ belongs to $(u,v)I_d$, since the differences to $B$ and to $c$ are independent coordinates. The latter ideal is killed by $y_E$ modulo $(\Ann_D(y_M),v)$. For the former spline let $P_0(T)$ be its polynomial. The trace equals $-\sum_{i\in E}w_iP_0(X_i)$ in $D$. Modulo $v$, the product $y_E$ kills this trace by the moment of
\[
      P_0(T)\prod_{i\in E}(y_i-T_y).
\]
Indeed only the two marks contribute to this moment, with the common multiplier $y_E$. This proves the surjection.

In $D/\Ann_D(y_M)$ use order $M<B<E<c$. The scalar pieces count parent choices with the edges from $M$ to $d$ forbidden. This is the attained upper calculation of \cite[Section 3]{T}, valid because $M$ comes first. The quotient by $v$ retains all terms with $c$ at height zero. The ideal generated by $y_E$ contains in its associated graded every piece with heights positive throughout $E$. These count precisely the trees of $G$ containing $dc$. In fact $c$ points to $d$, and a height-zero vertex of $E$ would follow an increasing chain in $E$ terminating at one of the two marks. Conversely a forbidden edge between $E$ and the two marks requires such a height-zero vertex. This proves the lower count.

For comparison, the unaveraged upper count $D_A+H$ at one counts the same trees. Remove $dc$, treat the marks as two roots and use order $E<M<B$. Only $B$ may point to $d$, and only $A$ to $c$. Among the height-zero vertices, the parent counts in successive blocks are
\[
   L_0-1,\ldots,b\quad\big|\quad b,\ldots,z+1
                  \quad\big|\quad z+1,\ldots,2
\]
with a block omitted when empty. Their product is $(L_0-1)!\,b(z+1)$. The other parent counts are unchanged. Thus the lower and upper lengths agree. This proves \eqref{image} and the equality on both ends of the upper calculation, including fixed spaces and degrees.
\end{proof}

\section{Counting the trees off the marked edge}\label{count}
Set $\partial=q\partial_q-t\partial_t$ and evaluate at $(1,1)$ unless variables are shown. By \eqref{series} and \eqref{assdim},
\begin{equation}\label{der}
                          \dim L=\partial C .
\end{equation}
This holds on each fixed space. We compute this first derivative by marking a path.

For a colour $i$ write $\alpha_i$ for its multiplicity. Define
\[
 \Pi=\prod_{i\subset B}\binom N{\alpha_i}
     \prod_{i\subset M}\binom{N-1}{\alpha_i}
     \prod_{i\subset E}\binom k{\alpha_i}.
\]
We claim that
\begin{equation}\label{evaluation}
 C=\frac{\Pi}{k}\left(\frac{2m}{N}+\frac l{N-1}\right),
                  \qquad \partial C=\frac{\Pi}{k}\frac{ma}{N}.
\end{equation}

Use two plane trees rooted at $d,c$ with child colours at the roots restricted to $B,A$ respectively. Siblings are weakly ordered by colour, and along an edge away from the roots the colours are different. A root child has height zero. On any other step down a tree increase height by one at an ascent in colour and keep the height otherwise. As in \cite[Section 3]{TC}, the product of the parent counts divided by cell factorials counts these forests. For a cell of size $j$ with $p$ allowable parents outside the cell this gives $\binom{p+j-1}j$, the number of distributions of its ordered children among those parents. The existing vertices are distinguished by their positions. This construction in order of increasing height and decreasing colour gives the correspondence, including the two different lists at the roots.

Call a pair of vertices of different colours compatible if the heights agree or the higher vertex has larger colour and is one level higher. Twice the mean $q$ degree for fixed cells is the number of compatible pairs, plus the number of possible root edges, minus $k$. Indeed $[p]$ has twice mean degree $p-1$, and the cell factorials remove the pairs inside cells. The $t$ degree is the sum of the heights. Condition on the colour content in the two trees separately. The internal contributions to twice the mean difference vanish, since each tree by itself uses the symmetric one-root character with its indicated allowed set. This includes the empty tree at a root. The remaining terms are the crossing compatible pairs and the additional possible edges from height zero to the opposite root.

\begin{lemma}\label{cross}
Over all these forests, twice $\partial C$ counts marked vertices in the tree of $d$ whose colour belongs to $A$, together with marked vertices in the tree of $c$ whose colour belongs to $B$.
\end{lemma}
\begin{proof}
The additional root edges count the marked vertices of height zero. For a crossing pair, follow the path from the first root to its marked vertex, then read the other path backwards toward the second root. Omit the roots themselves. The word $i_0,\ldots,i_L$ starts in $B$ and ends in $A$. Consecutive colours differ. Let $j$, $1\le j\le L$, be the gap, let $s$ count the ascents of the word, and put $\epsilon_j=\one_{i_{j-1}<i_j}$. The right height minus the left height at the gap is $L-j-s+\epsilon_j$. Compatibility requires $\epsilon_j$ or $\epsilon_j-1$, so the allowed gaps are $L-s$ and $L-s+1$ inside $[1,L]$. Their number is $\one_{s>0}+\one_{L-s>0}$. These are exactly the tests that the final vertex has positive height when reading the entire path from $d$ and from $c$, respectively. Both readings obey the root condition at the start and the opposite root condition at the end.

\begin{center}
\begin{tikzpicture}[x=1.53cm,y=.83cm,>=Latex]
\foreach \i/\labelcolour/\hh/\rr in {0/5/0/2,1/3/0/1,2/4/1/1,3/1/1/0,4/2/2/0}{
 \node[circle,draw=sea,fill=pale,minimum size=7mm] (p\i) at (\i,0){$\labelcolour$};
 \node[above,sea] at (\i,.41){$\hh$};
 \node[below,rust] at (\i,-.41){$\rr$};
}
\foreach \i/\j in {0/1,3/4}\draw[thick](p\i)--(p\j);
\foreach \i/\j in {1/2,2/3}\draw[line width=1.2pt,dashed,rust](p\i)--(p\j);
\node[anchor=east,sea] at (-.45,.7){from $d$};
\node[anchor=east,rust] at (-.45,-.7){from $c$};
\node[anchor=east] at (-.45,0){colour};
\node[anchor=west,align=left] at (4.55,0){$L=4,\ s=2$\\gaps $2,3$};
\end{tikzpicture}
\end{center}

To check multiplicities, let $F_i$ count a subtree starting at colour $i$. A chosen child breaks the list of its colour into two lists, giving the factor $F_i/(1-F_i)$ relative to the unmarked series. Iterating along the path gives the same factor $\prod_{\nu=0}^L F_{i_\nu}/(1-F_{i_\nu})$ times the ordinary two-root series for each allowed gap or reading. This proves equality of the totals for every content.
\end{proof}

For distinct labels each mark counted by the lemma attaches to the opposite root and gives a spanning tree omitting $dc$. Such a tree has two inverse choices, deleting the first or the last edge on the path from $d$ to $c$. This proves the tree interpretation in Theorem~\ref{assign}.

For general colours put $\Phi_S(w)=\prod_{i\subset S}(1+x_iw)$ with formal colour variables $x_i$, and $\Phi=\Phi_K$. Introduce $w=t_0\Phi(w)$, where $t_0$ counts vertices off the roots. The subtree recursion $F_i=t_0 x_i\prod_{j\ne i}(1-F_j)^{-1}$ gives $(1-F_i)^{-1}=1+x_iw$. The unmarked forest series is $\Psi=\Phi_B\Phi_A$. Write
\[
       \beta=w\Phi_B'/\Phi_B,\qquad \alpha=w\Phi_A'/\Phi_A,
       \qquad \eta=w\Phi'/\Phi .
\]
Lagrange inversion gives the first expression in \eqref{evaluation} as
$[x^{\boldsymbol\alpha}w^k]\Psi\Phi^k(\alpha+\beta)/k$. Indeed an insertion of $x_iw/(1+x_iw)$ in a factor $(1+x_iw)^D$ multiplies the coefficient by $\alpha_i/D$.

Marking in the lemma gives the series for $\partial C$ as
\[
 \frac12\big(\Phi_A\,D_A^* \Phi_B+\Phi_B\,D_B^* \Phi_A\big)
                  =\Psi\left(\beta+\frac{\alpha\beta}{1-\eta}\right),
 \qquad D_S^*=\sum_{i\subset S}x_i\partial_{x_i},
\]
where derivatives include the dependence of $w$ on the variables. In fact $D_A^*w/w=\alpha/(1-\eta)$ and similarly for $B$. Change variables $t_0=w/\Phi(w)$ in coefficient extraction. The logarithmic Jacobian $1-\eta$ leaves
\[
         [x^{\boldsymbol\alpha} w^k]\Psi\Phi^k
                        \,\beta\big(1-(\eta-\alpha)\big)
             =\Pi\,\frac mN\left(1-\frac rk\right).
\]
The two insertions use disjoint colours. This proves \eqref{evaluation} and completes Theorem~\ref{assign}.

Adding the expressions gives the fixed dimensions for $W$. With singletons the result is \eqref{answer}. On a block of size $j$ the function $\sgn(\pi)D^{\len(\pi)}$ has fixed multiplicity $\binom Dj$. Products of Young fixed dimensions determine characters, so \eqref{trace} follows. The same fixed point counts on the critical group follow by the cycle determinant calculation in \cite[Section 6]{T}. Indeed the closed neighbourhood sizes of the three blocks are $N,N-1,k$. Passing from singleton cycles to the given cycles multiplies the determinant by the corresponding powers in \eqref{trace}, before the sign twist.

\section{The upper bound before the plane equations}
We show that both coordinates of the displacement carry the full simultaneous ideal to zero. This is where the gap between the two labels matters.

\begin{lemma}\label{gap}
For $d<c$, multiplication by either $u$ or $v$ on $Q^+$ factors through $L$. In fact, in the cyclic module before the plane moments,
\[
                              (u,v)\ii=0 .
\]
\end{lemma}
\begin{proof}
Let $\ii_0$ be the ideal assigning both marks to $B$. In the polynomial ring we have
\begin{equation}\label{split}
               \ii=I_d+\left(\prod_{j\in M}(X_c-X_j)\right)\ii_0.
\end{equation}
Use the differences $X_j-X_c$ for $j\in M$ as free variables. On assigning $c$ to one such $j$, the coefficients of every monomial missing this difference pair must belong to $I_d$. Indeed the ideal of the single assignment is the product by independence of the differences to $d$. Every coefficient also belongs to $\ii_0$, by assigning both marks to $B$. This proves \eqref{split}, including the reverse containment. The ideal $(u,v)I_d$ vanishes by the prefix trace supported at $d$.

First omit the intermediate labels and set $z_i=0$ on the labels beyond $c$. Write $Y_i=w_i z_i$. For $P_0(T,S)$ vanishing on $B^2$, with arbitrary polynomial coefficients, put
\[
                 G(T,S)=(\ell(T)-\ell(X_c))P_0(T,S).
\]
Move each of the two sums from $\{d,c\}$ to $B$ by the positive moments. This gives
\[
        \sum_{i,j\in\{d,c\}}Y_iY_j G(X_i,X_j)=0.
\]
The terms with first argument $c$ vanish. The diagonal term with first argument $d$ vanishes by the positive moment of $z^2G(T,T)$, since the values on $B$ and at $c$ are zero. Thus $Y_dY_cG(X_d,X_c)=0$. This proves the required relation without a gap, including unequal weights.

For completeness we specify how to carry every relation in this last calculation through the gap. In the quotient by terms with a label beyond $c$, denote $Y_iY_c$ by $e_i$, $i<c$. For $S=[1,c-1]$ the presentation \cite[Theorem F]{Al} gives the following relations on these generators, written as vectors with $P$ coefficients:
\begin{equation}\label{vector}
 \left(\prod_{j\in S}(X_c-X_j)\right)P^S,\quad
 (P_1(X_i))_{i\in S}\quad(P_1(X_c)=0),\quad
 \left(\prod_{j\in S\setminus i}(X_c-X_j)\right)
                    \left(e_i+\frac{w_i}{w_c}\sum_{j\in S} e_j\right).
\end{equation}
Only the displayed relations are needed for the full set. For the list with the gap omitted use completeness of the presentation, with $S=B\cup\{d\}$. Equivalently the proof of that presentation eliminates squares by the weighted linear moment and interpolates the skew array of off-diagonal coefficients on $S$.

Restore $M$ and kill $e_i$ for $i\in M$, which are earlier terms. Each relation on the shorter list multiplied by any element of $\prod_{j\in M}(X_c-X_j)$ belongs to the displayed relations for the longer list after this projection. The first and last products acquire exactly these new factors, and the middle polynomial may just be multiplied by the same coefficient. This transfers the result for $\ii_0$ to the second term of \eqref{split}. The proof works with any extra spectator variables in the coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We obtain a dimension bound at each pair:
\begin{equation}\label{bound}
       \dim Q^+=\dim(Q^+/vQ^+)+\dim vQ^+
                       \le C(1,1)+\dim L=\kappa(G).
\end{equation}
Here the first term uses $T\twoheadrightarrow Q^+$ and the second uses Lemma~\ref{gap}. The two counts on the right are complementary subsets of spanning trees.

To see why this forces equality, let $R_{n;2}$ denote the part of $z$ degree two of the full ring, forgetting the common shift. We use two results from the Theta calculation. By \cite[Theorems A and A$'$ and Section 13]{TV}, the dimension in this degree is independent of the weights and the operators generate the full harmonic dual here. Indeed the row partitions contributing to a weight with third exponent two have third part at most two. Equivalently, polarizing the two positions gives the tensor of two degree-one odd rows, from which one removes the exterior square. The resulting Frobenius characteristic at ordinary weights is $\Theta_{h_2}\nabla e_{n-2}$ \cite[Theorem A]{TP}. By \cite[Theorem E]{TP}, at $q=t=1$ its dimension is the sum of the graphical counts over the two-level profile with two upper labels. With singleton colours this is precisely
\[
                 \dim R_{n;2}=\sum_{1\le d<c\le n}\kappa(G_{d,c}).
\]
The comparison is immediate for $n\le2$. The left side is also the sum of the dimensions of $Q$ over these pairs. Thus every inequality in \eqref{bound} and every quotient map $Q^+\to Q\to\cV^\vee$ is an equality in dimension.

It follows that $Q^+/vQ^+=T/vT$, and the same holds in every direction by equivariance. The map to $W$ is onto, and \eqref{W} shows that the lengths agree. All identifications are cyclic and bigraded. This proves \eqref{colon} by \eqref{image} and proves the character assertions by Section~\ref{count}. When $l=0$ the transposition of equally weighted marks preserves the presentation and the quotients. Its ungraded trace, with the other blocks as in \eqref{trace}, is $-mN^{b-1}k^{e-1}$ by \cite[Section 5]{AC} at ordinary weights. The same calculation there applies to admissible weights with equal marks, since the signed exchange on the horizontal piece uses only the two equal weights and the common kernel assertion. We give the argument below.
\end{proof}

\subsection{The exchange of the two marks}
Suppose $l=0$, $w_d=w_c$, and let $\tau$ interchange the marks. Write $H^\tau$ for the trace series, $H^-$ for the character of the alternating part. Other block permutations can be inserted. On $L/vL$ the kernel of $u$ is symmetric. To recall the argument of \cite[Section 5]{AC}, use coordinates centred at the midpoint in the horizontal filtration. In each scalar piece the assignments give two evaluations of the same monic polynomial $P_B$ in the two horizontal positions. Before fixing translation, the annihilator of their difference is generated by the symmetric divided difference of $P_B$, by monic cancellation. Its multiples are symmetric since the difference kills it. The assertion survives the remaining parameters, including the midpoint condition, because the quotient identifying the positions is Cohen--Macaulay of the same dimension, with one fewer variable and one fewer monic equation. For each next parameter $p$, if $uf=p g$, regularity modulo $u$ gives $g=u g'$ and $f-pg'$ lifts the kernel class. This proves the assertion on the filtration and hence on the module.

Consequently $H^\tau=D_A+(q-1)H^-$. The two pencil calculations give
\[
  \chh^\tau L=\frac{qH^\tau(q,t)-tH^\tau(t,q)}{q-t},\quad
  C^\tau=D_A-qH^\tau,\qquad \chh^\tau W=C^\tau-t\chh^\tau L.
\]
Indeed the displacement changes sign, and the two image identifications in Sections~3 and~5 preserve the action with this sign. At one the result is $-(D_A+H)/2=-C/2$, as claimed.

\subsection{How many directions are needed?}\label{directions}

Put $\mathfrak a=(u,v)$ and let $M$ be either $W$ or $L$.
For $j\ge0$ set $F_j=0:_M\mathfrak a^j$, so $F_0=0$.
All series in $u,v$ act by finite sums.

\begin{theorem}
If $f\in\mathbb C[[u,v]]$ has order $j>0$, then
$\ker(f^b:M\to M)=F_{bj}$ for every $b\ge1$.
In particular its Jordan type depends only on $j$.
On $W$ the number of blocks for any series of order one equals the
number of spanning trees containing $dc$.

In plane degree $e\ge0$ put
$\mathcal E_e|_{[\ell]}=(M/\ell M)_e$ for the pencil
$\ell=\alpha u+\beta v$. Write its splitting on $\PP^1$ as
$\bigoplus_i\OO(a_i)$. For any $s$ distinct directions the kernel
of the simultaneous restriction on $M_e$ has dimension
\[
                    \sum_i\max(0,a_i+1-s),\qquad 0\le a_i\le e.
\]
In particular $e+1$ directions always suffice in both
\eqref{sat} and the rotated form of \eqref{colon}.
\end{theorem}
\begin{proof}
For any nonzero $\ell$ one has $\ker\ell=F_1$.
Thus $\ell x\in F_h$ precisely when $\mathfrak a^h x\subseteq F_1$,
or $x\in F_{h+1}$. Every homogeneous binary form factors into
linear forms. Its action in degree $j$ therefore takes
$F_h\setminus F_{h-1}$ into $F_{h-j}\setminus F_{h-j-1}$ for $h>j$.
Terms of higher order land in $F_{h-j-1}$ and cannot cancel it.
This proves the assertion for $f^b$ by taking its leading form.
The number of blocks in order one is $\dim W/vW=C(1,1)$.

The common kernel gives the exact sequence
\[
 0\longrightarrow (M/F_1)_{e-1}\otimes\OO(-1)
 \xrightarrow{\ \ell\ } M_e\otimes\OO\longrightarrow\mathcal E_e
 \longrightarrow0 .
\]
The negative degree term is zero if $e=0$. Constant rank makes the
cokernel a vector bundle, and vanishing of both cohomology groups
of $\OO(-1)$ identifies $M_e$ with its full space of sections.
By the splitting theorem on the projective line and global generation
the summands have nonnegative degrees. Vanishing at $s$ distinct
points twists by $-s$, proving the count.

For the bound choose coordinates so the tested directions have
finite slopes $a$. A shear carrying $v-au$ to $v$ acts on a
degree-$e$ representative by a polynomial in $a$ of degree at most
$e$. Its class modulo $v$ vanishes identically if it vanishes at
$e+1$ slopes. It then vanishes at the remaining projective point by
regularity of the section. The count forces $a_i\le e$.
\end{proof}

\section{Exchanging the two ends}
Use the same graph and the same vertex weights, now fixing $d$ as root. In numerical order give the remaining vertices the list
\[
           B,\ E,\ c,\ M\qquad\text{with heights}\qquad
                   (0^m,1^r,0,1^l).
\]
The graph of this schedule is $G$. The marks are at the lower end. The third degree $r+l$ can grow independently of the number $m$ of common neighbours.

\begin{maintheorem}\label{reverse}
The dual operator coefficient quotient for this schedule maps onto $W$, at all admissible weights. In particular the operators give at least $\kappa(G)$ independent coefficients, including the full bigraded character \eqref{W} as a subcharacter. The quotient by any one linear coordinate of the displacement agrees throughout the chain from $T$ to the dual operator coefficient quotient. For $l=0$ the full comparison is \cite[Section 4]{AC}.
\end{maintheorem}
\begin{proof}
The earlier monomials of this degree are precisely those divisible by $z_c z_M$, where $z_M=\prod_{i\in M}z_i$. Indeed they must contain $M$ and then meet $c$, since otherwise the target already takes all of $E$. Substitute $z_i=y_i$. This sends the target to $y_E y_M$ and the earlier space into $(v y_M)D$. These tests belong to the operator space. On duals, start with a plane harmonic annihilating the ideal $(v y_M)D$, replace $y$ by $y+z$, and take the part of degree $r+l$ in $z$. This lift is available by the weighted plane operator theorem \cite[Section 6]{R}, and every earlier coefficient vanishes by differential pairing. Varying the plane harmonic tests the full quotient \eqref{colon}. Since this is $T/vT$, rotating the coordinates proves both assertions.
\end{proof}

For instance $m=2,l=1,r=4$ gives $N=9$ and by \cite[Theorem C]{P} the comparisons in degrees two and five both give the same number $\kappa(G)=274\,743$. Of these trees $148\,176$ omit $dc$. More generally all the comparisons persist on adjoining successive complete blocks at the root by \cite[Theorems B and C]{Al}.

\medskip
\noindent\textbf{Question.}
In the last orientation, does $(u,v)\ii$ vanish in $Q^+$ for every gap $l$? This would prove equality in Theorem~\ref{reverse} by \eqref{bound}. The transfer in Lemma~\ref{gap} uses the specific relations on degree-two monomials. The companion paper \cite{P} reduces this to explicit tests and proves the comparison for every $m\le2$ and also for $m=3,l=1$.

\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography keys \texttt{T}, \texttt{Al}, \texttt{TC}, \texttt{AC}, \texttt{TP}, \texttt{P}, \texttt{R}.

\end{document}